%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\kiwirunningheads

\kiwititle{Girth of norm spheres}{Norm spheres of girth greater than the Euclidean circumference}
\kiwiauthor
\date{January 2, 2027}
\subjclass[2020]{Primary 46B20; Secondary 53C60, 52A21}
\keywords{Minkowski girth, antipodal distance, norm sphere, systole}

\begin{document}
\begin{abstract}
We construct analytic strongly convex norm spheres in three dimensions, arbitrarily close to the round sphere, with unrestricted Minkowski girth strictly greater than $2\pi$. This disproves Schäffer's conjecture. We compute the second variation of girth at the round sphere, allowing the minimizing path to leave its plane. A finite interval computation and a trigonometric derivative estimate give a uniform lower bound over all planes. Interpolation also yields nonellipsoidal examples with girth exactly $2\pi$.
\end{abstract}
\maketitle

\input{argument}
\input{references}

\end{document}

%% file: argument.tex
\section{Introduction}

The shortest way between antipodes of a Euclidean sphere is a
semicircle. If we perturb the sphere and use the new norm to measure
lengths, both the metric and the minimizing curve change. Even a
perturbation that lengthens every planar section could allow a shorter
curve to leave its plane. We compute the saving from this freedom and
exhibit a perturbation for which it is too small to restore the
Euclidean bound.

The \emph{girth} of a norm ball is twice the infimum, over points
$x$ of its boundary, of the intrinsic distance from $x$ to $-x$ on
that boundary. Lengths use the ambient norm. Equivalently, we minimize
length over rectifiable loops with $\gamma(\theta+\pi)=-\gamma(\theta)$.
We say \emph{unrestricted} because the loops need not lie in a plane.
The half-turn divides such a loop into two arcs of equal length, and
any antipodal path extends to a loop by adjoining its negative.
In dimension three this gives twice the length of a shortest
noncontractible loop in the induced metric on $\mathbb{RP}^2$.

Schäffer~\cite[p.~97]{Sch} conjectured that in dimension greater
than two the girth is at most $2\pi$, with equality precisely for
inner product norms. See Álvarez Paiva~\cite[p.~361]{AP}
and~\cite[Problem~6]{Hilbert}. We give counterexamples to both
assertions in dimension three.

\begin{theorem}\label{th:strict}
There are origin-symmetric, real-analytic, strongly convex unit balls in \(\mathbb R^3\), arbitrarily \(C^\infty\)-close to the Euclidean unit ball, whose unrestricted Minkowski girth exceeds \(2\pi\). For the polynomial \(f\) of Section~\ref{sec:polynomial} and the ball $B_\epsilon$ with radial function \(\rho_\epsilon(u)=e^{\epsilon f(u)}\), there exists \(\epsilon_0>0\) such that
\[
  \operatorname{girth}(B_\epsilon)\ \ge\ 2\pi+\frac{\pi}{32}\epsilon^2
  \qquad(0<|\epsilon|<\epsilon_0).
\]
\end{theorem}

\begin{theorem}\label{th:eq}
Every $C^\infty$ neighbourhood of the Euclidean ball in $\mathbb R^3$
contains an origin-symmetric, real-analytic, strongly convex body
of girth $2\pi$ that is not an ellipsoid.
\end{theorem}

Schäffer asked whether every symmetric convex body in three dimensions
has a central plane section of self-perimeter at most $2\pi$
\cite[p.~31]{AT}. Each such section gives an admissible loop, so in
Theorem~\ref{th:strict} every such perimeter exceeds $2\pi$.
This answers the question in the negative.
Whether the two girth examples exist in each dimension $n\ge4$
remains open here.

A different metric on the sphere, the quotient metric, assigns
a tangent vector $v$ at $x$ the length $\inf_\lambda\|v+\lambda x\|$.
For the quotient metric Bernig~\cite[Corollary~1.2]{Bernig} proved
that the girth is at most $2\pi$ in every dimension, with equality
precisely for ellipsoids. See also Faifman~\cite[Remark~2.8]{F}.
Here the length of $v$ is $\|v\|$.

For a radial perturbation $e^{\epsilon f}$ we find that girth equals
$2\pi+\epsilon^2\min_n Q_*(n)+O(|\epsilon|^3)$. For each plane normal
$n$, the quadratic form $Q_*$ depends on the Fourier coefficients of
$f$ and its normal derivative along the great circle. Its negative
term measures the saving from motion transverse to the circle.
For a polynomial of degree 24 we check positivity on a finite grid
and extend it to all $n$ by Bernstein's inequality. Interpolation
with a quartic perturbation gives the equality examples.

Both examples appear in the manuscript I pushed to GitHub on
17 December 2026 (commit \texttt{d52438cd}). Wang's preprint of
29 December~\cite{W} gives the strict inequality using a polynomial
of degree ten. Wang's second preprint, dated 30 December~\cite[Theorem~1.1]{W2},
gives both examples using a polynomial of degree twelve. Both
preprints allow nonplanar variations and certify positivity in the
Bernstein basis. Version~2 of~\cite{W2} also constructs examples in
every finite dimension with all central plane perimeters greater
than $2\pi$. This last property controls only planar loops.

\section{The perturbation and its unrestricted second variation}

\begin{lemma}\label{lem:gauge}
For every smooth even $f$ on $S^2$ and all sufficiently small
$|\epsilon|$, the function
\[
  \phi_\epsilon(x)=|x|e^{-\epsilon f(x/|x|)}\quad (x\ne0),
  \qquad \phi_\epsilon(0)=0
\]
is a strongly convex norm. Its unit sphere is real-analytic if $f$ is.
\end{lemma}

\begin{proof}
On $|x|=1$ the Hessian of $\phi_\epsilon$ converges uniformly to
the orthogonal projection onto $x^\perp$. Its restriction to
$x^\perp$ is therefore positive definite, and homogeneity gives
$D^2\phi_\epsilon(x)x=0$. Scaling gives convexity on lines missing
the origin. On a line through zero the restriction is a positive
multiple of absolute value by evenness. Hence $\phi_\epsilon$ is
a norm. The Hessian of $\tfrac12\phi_\epsilon^2$ converges uniformly
to the identity on the sphere and is homogeneous of degree zero,
so it is positive definite away from zero. The radial parametrization
$u\mapsto e^{\epsilon f(u)}u$ gives the analyticity assertion.
\end{proof}

Write $B_\epsilon$ for this unit ball and $\|\cdot\|_\epsilon=\phi_\epsilon$.

Let \((e_1,e_2,n)\) be an orthonormal frame, let \(e(\theta)=e_1\cos\theta+e_2\sin\theta\), and set
\[
 F(\theta)=f(e(\theta)),\qquad A(\theta)=Df(e(\theta))[n],\qquad
 Rh(\theta)=h(\theta+\pi/2).
\]
Take a smooth \(\pi\)-antiperiodic function $\eta$, so $\eta(\theta+\pi)=-\eta(\theta)$. The radial image \(\gamma=e^{\epsilon f(u)}u\) of
\(u=(e+\epsilon\eta n)/\sqrt{1+\epsilon^2\eta^2}\)
is an antipodal closed curve.

\begin{lemma}\label{lem:length}
Uniformly over frames and over any bounded set of profiles in $C^1$,
\begin{equation}\label{eq:length}
 \ell_\epsilon(\gamma)=2\pi+\epsilon^2\Bigl[
 Q(F)+\int_0^{2\pi}\big\{\tfrac12(\eta'^2-\eta^2)+g\eta\big\}d\theta
 \Bigr]+O(|\epsilon|^3),
\end{equation}
where
\[
 Q(F)=\int_0^{2\pi}\{\tfrac12(F-RF)^2+\tfrac12 (F')^2+F'(RF)'\}d\theta,
 \qquad g=A+(RA)'.
\]
\end{lemma}

\begin{proof}
The direction of $\gamma'$ is
\[
 w=\frac{u'+\epsilon\,df(u)[u']u}{|u'+\epsilon\,df(u)[u']u|}.
\]
The exact norm speed is
\[
 \|\gamma'\|_\epsilon
 =e^{\epsilon(f(u)-f(w))}|u'|
 \sqrt{1+\epsilon^2\{df(u)[u']/|u'|\}^2}.
\]
Expanding the two factors involving $u'$ gives
\[
 |u'|=1+\tfrac12\epsilon^2(\eta'^2-\eta^2)+O(|\epsilon|^3),
 \qquad w=e'+\epsilon(\eta'n+F'e)+O(\epsilon^2).
\]
Since $Df(e')[e]=-(RF)'$, we have
\[
 f(u)=F+\epsilon\eta A+O(\epsilon^2),\qquad
 f(w)=RF+\epsilon\{\eta'RA-F'(RF)'\}+O(\epsilon^2).
\]
The first-order integral $\int_0^{2\pi}(F-RF)\,d\theta$ vanishes.
The square root contributes $\tfrac12(F')^2$ at second order.
Integrating $-\eta'RA$ by parts gives the asserted linear term.
The exact speed is smooth in $\epsilon$, the frame and the two
numbers $\eta(\theta),\eta'(\theta)$ on a compact parameter set
for each prescribed $C^1$ bound. This gives the uniform remainder.
\end{proof}

Let $L=-\partial_\theta^2-1$ on $\pi$-antiperiodic functions, with
the integral inner product on $[0,2\pi]$. Its kernel consists of the
first harmonics, and it is positive on their orthogonal complement.
Since $A$ is antiperiodic, $g$ is obtained by multiplying its odd
Fourier modes by $1+im i^m$, which vanishes for $m=\pm1$.
Taking the inverse on the complement, put
\begin{equation}\label{eq:opt}
 Q_*(n)= Q(F)-\tfrac12\langle g,L^{-1}g\rangle .
\end{equation}
The coefficient of $\epsilon^2$ in~\eqref{eq:length} is exactly
\[
 Q_*(n)+\tfrac12\langle\eta+L^{-1}g,L(\eta+L^{-1}g)\rangle .
\]
Thus $Q_*(n)$ is the minimum over profiles. Changing the basis of
$n^\perp$ reparametrizes the same family of curves, so this minimum
depends only on the plane.

\begin{proposition}\label{prop:var}
For every smooth even $f$ on $S^2$,
\begin{equation}\label{eq:var}
 \operatorname{girth}(B_\epsilon)=
 2\pi+\epsilon^2\min_{n\in S^2}Q_*(n)+O(|\epsilon|^3).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Upper bound.}
The profiles $-L^{-1}g$ depend continuously on the frame in $C^1$.
Indeed, integration by parts gives uniform rapid decay of the
Fourier coefficients of $g$ over the compact frame space.
We can therefore take a frame minimizing $Q_*$ and use its optimal
profile in Lemma~\ref{lem:length}.

\emph{Lower bound.}
We start from a shortest noncontractible loop with no assumption
on its shape. Pull the norm lengths radially back to $S^2$ and pass
to the quotient by $u\mapsto-u$. By Lemma~\ref{lem:gauge} the resulting
metric on $\mathbb{RP}^2$ is smooth, reversible and strongly convex.
On unit round tangent vectors it is $1+O(|\epsilon|)$ uniformly.
A minimizing sequence of constant-speed loops is thus uniformly
Lipschitz in the round metric. A subsequence converges uniformly.
The limit remains noncontractible since sufficiently close loops are
homotopic by short round geodesics. Lower semicontinuity of length
gives a minimizer. Each sufficiently short subarc minimizes length
locally, since a shorter replacement in a contractible neighbourhood
would preserve the homotopy class. This applies also at the join.
By local Finsler geodesic theory~\cite[Chs.~5--6]{BCS}, the loop
at constant speed is a smooth periodic geodesic.

Lift the loop to $S^2$ and continue it by its negative. At constant
Finsler speed on $[0,2\pi]$ this doubled geodesic satisfies
$u(\tau+\pi)=-u(\tau)$. Its length is the girth. Since the round
noncontractible systole is $\pi$, metric comparison gives Finsler
speed $1+O(|\epsilon|)$ and hence the same estimate for round speed.

On $1/2\le |u'|\le2$ the geodesic equation depends smoothly on
$\epsilon$, since the velocity Hessian of the energy is uniformly
positive definite. Its acceleration therefore differs from the
round one at the same position and velocity by $O(|\epsilon|)$.
In ambient coordinates this gives
\[
 u''+u=(1-|u'|^2)u+\nabla_\tau u'=O(|\epsilon|).
\] Take the unit-speed round circle with the same initial point and initial tangent direction. The initial velocities differ by \(O(|\epsilon|)\). The elementary variation-of-constants formula for \(\partial_\tau^2+1\) gives uniform \(C^1\) closeness \(O(|\epsilon|)\) over the full interval to that round circle.

Write the projected curve in the circle plane in polar coordinates.
Its radius is $1+O(|\epsilon|)$ and the derivative of its longitude
is $1+O(|\epsilon|)$ by the $C^1$ estimate. The longitude thus increases,
with total change $2\pi$ since this change is a multiple of $2\pi$
close to $2\pi$. Reparametrize by longitude $\theta$. The height
$h=u\cdot n$ remains $O(|\epsilon|)$ in $C^1$ and
\[
 u=\sqrt{1-h^2}\,e(\theta)+hn,
 \qquad \eta=\frac{h}{\epsilon\sqrt{1-h^2}} .
\]
This is the graph of Lemma~\ref{lem:length} with uniformly bounded
$C^1$ profile. Antipodal symmetry shifts longitude by $\pi$, so
$\eta$ is antiperiodic. Dropping the nonnegative square after
\eqref{eq:opt} bounds the second-order coefficient below by $Q_*(n)$,
and hence by its minimum over planes. The uniform error estimate
now proves~\eqref{eq:var}.
\end{proof}

\section{The exact polynomial and Fourier coefficients}\label{sec:polynomial}

To reduce the search for a positive minimum to one sector of normals,
we impose invariance under all signed coordinate permutations.
Such polynomials are symmetric in the squared coordinates. On $S^2$
their first elementary symmetric function is one, so two generators suffice,
\[
 r=(3\textstyle\sum x_i^4-1)/2,\qquad t=27x_1^2x_2^2x_3^2 .
\]
The simplest trial $r$ fails. On the plane normal to $(1,1,1)$ its
restriction is constant, yet its normal derivative gives
$Q_*=-2\pi$ (Section~\ref{sec:eq}). We therefore search among
linear combinations of the eighteen nonconstant monomials $r^it^j$
with $4i+6j\le24$. For each normal the positivity condition is
a quadratic inequality in their coefficients. The search gave
$f=\sum_{i,j}(c_{ij}/1000)r^it^j$ with the following numerators.

\[
\begin{array}{rrr|rrr|rrr}
i&j&c_{ij}&i&j&c_{ij}&i&j&c_{ij}\\ \hline
0&1&-6249&1&2&-20151&3&1&398904\\
0&2&631&1&3&-25018&3&2&-67179\\
0&3&9594&2&0&169303&4&0&551241\\
0&4&-6558&2&1&-268088&4&1&-215909\\
1&0&-33318&2&2&69638&5&0&-372659\\
1&1&73021&3&0&-418243&6&0&101677\\
\end{array}
\]

The degree is 24 in the coordinates $x_i$, and \(f\) is invariant under every signed coordinate permutation. If \(H_m^c,H_m^s\) denote the real cosine/sine coefficients of the periodic function \(H\) at positive frequency \(m\), formula~\eqref{eq:opt}, divided by \(\pi\), becomes
\begin{equation}\label{eq:fourier}
 q_*(n)=Q_*(n)/\pi=\sum_{m=3}^{24} w_m\big((H_m^c)^2+(H_m^s)^2\big),
\end{equation}
where \(H=F\) for even \(m\), \(H=A\) for odd \(m\), and
\[
  w_m=\begin{cases}
  3m^2/2,&m\equiv0\pmod4,\\
  2-m^2/2,&m\equiv2\pmod4,\\
  -(m-1)/(2(m+1)),&m\equiv1\pmod4,\\
  -(m+1)/(2(m-1)),&m\equiv3\pmod4 .
  \end{cases}
\]
Indeed \(R\) on even frequency is \((-1)^{m/2}\), and at odd frequency the Jacobi correction contributes
\(-|1+im i^m|^2/(2(m^2-1))\).
The missing frequencies 0, 1, and 2 have zero coefficient. \(A\) has degree at most 23 in circle parameter. The formula is independent of basis choice in \(n^\perp\), of reflection of the circle parameter, and of the sign of \(n\), since each sine/cosine coefficient pair contributes its squared Euclidean norm. Coordinate symmetries of \(f\) therefore preserve \(q_*\).

\section{From finitely many normals to the sphere}

Set $N=72$ and consider the $2701$ normals
\[
 n_{ij}=\frac{(N,i,j)}{\sqrt{N^2+i^2+j^2}},\qquad 0\le j\le i\le N.
\]
\begin{lemma}[Computer-assisted]\label{lem:grid}
At every grid normal,
\begin{equation}\label{eq:grid}
 \frac14<q_*(n_{ij})<\frac32.
\end{equation}
\end{lemma}

\begin{proof}
We ran the program in Remark~\ref{rem:program} to evaluate
\eqref{eq:fourier} at all $2701$ normals using outward-rounded
intervals with denominator $2^{80}$. The table gives the smallest
lower endpoint and the largest upper endpoint. Comparing them
with~\eqref{eq:grid} by integer multiplication proves the lemma.

\[
\begin{array}{c|c|c}
\text{endpoint}&\text{numerator for denominator }2^{80}&(i,j)\\\hline
\min\text{ lower}&309443338677791705961545&(29,15)\\
\max\text{ upper}&1748343925195130983768200&(0,0)
\end{array}
\]
\end{proof}

\begin{remark}[Replication]\label{rem:program}
To reproduce the table, open the following directory in~\cite{Archive}.
\begin{center}
\path{results/discrete-geometry-and-tilings/s0002-schaffer-girth/}
\end{center}
Run \texttt{schaffer-girth-interval-verifier.js} with Node.js.
With $J=N^2+i^2$ and $K=J+j^2$, the frame vectors are
\[
 e_1=(i,-N,0)/\sqrt J,\qquad
 e_2=(jN,ji,-J)/\sqrt{JK}=n_{ij}\times e_1.
\]
The Fourier integrands have trigonometric degree at most 48, so
the 64 equally spaced angles $k\pi/32$ give their exact means.
Indeed, each nonconstant mode of order at most 48 sums to zero.
The products with $\cos m\theta$ and $\sin m\theta$ have period
$\pi$, so each real amplitude is $1/16$ times the sum over the
first 32 samples.

Four half-angle steps from $\cos(\pi/2)=0$, followed by angle addition,
enclose every sine and cosine. At each sample the program evaluates
$f(e)$ and $\nabla f(e)\cdot n$ by termwise differentiation. It
tightens intervals using $0\le r,t\le1$ (by Cauchy--Schwarz and
the arithmetic--geometric mean inequality) and the unit bounds
on coordinates. Products use all four endpoint pairs, and a square
has lower endpoint zero if the input contains zero. Signed integer
floor and ceiling and integer square roots give outward rounding.
\end{remark}

\begin{proposition}\label{prop:all}
For every $n\in S^2$ we have $q_*(n)\ge1/16$.
\end{proposition}
\begin{proof}

As $n$ moves along a unit-speed great circle, transport the frame by the corresponding spatial rotation. Its entries are trigonometric polynomials of degree at most one in arclength, so both the \(F\) and the \(A\) Fourier amplitudes are trigonometric polynomials of degree at most 24 in arclength. For \(A\) use polynomial degree at most 23 for \(\nabla f\) and one further linear factor \(n\). Thus~\eqref{eq:fourier} has degree at most 48 along each great circle. If \(U=\|q_*\|_{\infty,S^2}\), Bernstein's trigonometric inequality~\cite{Zygmund} applied twice bounds the second derivative on every unit-speed great circle by \(48^2U\).

By symmetry we can take the normal to be \((1,a,b)/\sqrt{1+a^2+b^2}\), \(0\le b\le a\le1\). Rounding \(Na,Nb\) to nearest integers with ties rounded up preserves order and gives spherical distance at most \(\sqrt2/(2N)\) to the sampled normal. Indeed the normalized chart has differential of operator norm at most one, so the length of the image of the straight parameter segment is no greater than the length of the segment. At a global extremum the first derivative vanishes along every circle. Consequently its value differs from the nearest sampled value by at most
\(\frac12\,48^2U(\sqrt2/(2N))^2=U/9\).
Apply this first at a point attaining absolute value \(U\), obtaining \(U\le 3/2+U/9\), hence \(U\le27/16\). Then apply the same bound at a global minimum and use Lemma~\ref{lem:grid} to get
\[
                  \min_{n\in S^2} q_*(n)\ge\frac14-\frac{U}{9}
                       \ge\frac1{16}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:strict}]
By Proposition~\ref{prop:all}, the second-order coefficient in
\eqref{eq:var} is at least $\pi/16$. For sufficiently small
$|\epsilon|$ the error is bounded by $\pi\epsilon^2/32$.
Lemma~\ref{lem:gauge} gives strong convexity and analyticity, and
the radial functions converge to one in $C^\infty$.
\end{proof}

\section{Equality away from the Euclidean ball}\label{sec:eq}

\begin{proof}[Proof of Theorem~\ref{th:eq}]
With $r$ and $f$ as in Section~\ref{sec:polynomial}, set
$f_s=(1-s)r+sf$ for $0\le s\le1$. The balls $B_{\epsilon,s}$
with radial functions $e^{\epsilon f_s}$ are real-analytic and
strongly convex for a common range of small $|\epsilon|$.
Indeed $\|f_s\|_{C^2}\le\max(\|r\|_{C^2},\|f\|_{C^2})$, so the
Hessians in the proof of Lemma~\ref{lem:gauge} converge uniformly
in $s$.

At \(s=0\) the plane \(x+y+z=0\) has \(r=1/4\) on its unit circle. On this circle the coordinates satisfy \(xy+yz+zx=-1/2\), so \(\sum x^2y^2=1/4\) and \(\sum x^4=1/2\). In the frame with \(n=(1,1,1)/\sqrt3\), \(e_1=(1,-1,0)/\sqrt2\), \(e_2=(1,1,-2)/\sqrt6\), the normal derivative is \(6(x^3+y^3+z^3)/\sqrt3=\sqrt2\sin3\theta\). Thus \eqref{eq:fourier} gives \(Q_*(n)=0-\pi(\sqrt2)^2=-2\pi\).
By Proposition~\ref{prop:var}, the girth is therefore strictly below
$2\pi$ for every sufficiently small nonzero $\epsilon$. At \(s=1\) Theorem~\ref{th:strict} gives girth strictly above \(2\pi\).

Fix a nonzero $\epsilon$ below both endpoint thresholds in absolute
value and within the common convexity range. The induced norms on the tangent bundle of the same radial parameter sphere vary uniformly continuously in \(s\) on the compact round unit tangent bundle and are uniformly positive there. Their ratios tend uniformly to one as \(s\) tends to a point, so all curve lengths and their antipodal minimum compare multiplicatively, proving continuity of girth. Some \(s\in(0,1)\) therefore has girth exactly \(2\pi\).

Every body has all signed-coordinate-permutation symmetries. An origin-centered ellipsoid with those symmetries is a Euclidean ball, by first diagonalizing its quadratic form under coordinate sign changes and then equating the diagonal entries by permutations. However \(f_s\) is nonconstant even on a coordinate-plane circle, where \(t=0\) and \(r\) ranges over \([1/4,1]\). For \(s>0\), its coefficient of \(r^6\) is \(s(101677/1000)\ne0\). For \(s=0\) it is just \(r\). Thus no body along the path is an ellipsoid for nonzero \(\epsilon\). As $\epsilon\to0$ the radial functions converge to one in $C^\infty$
uniformly in $s$, which proves the assertion.
\end{proof}

%% file: references.tex
\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The archived Lean proof establishes the strict and equality examples
by a different route. It controls arbitrary absolutely continuous
loops and uses a polynomial identity in stereographic coordinates.
For the polynomial of Section~\ref{sec:polynomial} it gives the
stronger lower bound $2\pi+(\pi/12)\epsilon^2$ for all sufficiently
small nonzero $\epsilon$. Lean establishes uniform comparison
with the Euclidean norm. The $C^\infty$ convergence of the radial
functions, the grid computation and the general expansion~\eqref{eq:var}
are established separately here. See \path{formalization/S0002-SCOPE.md}
in~\cite{Archive} for instructions for checking the Lean proofs.
Alongside the interval program of Remark~\ref{rem:program},
\texttt{schaffer-girth-laurent-verifier.js} checks the grid with
integer arithmetic on Laurent coefficients.

To accommodate Hexagon's file-count limit, the sources of the
155 project modules are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.
The two grid programs are stored separately in \path{anc/grid.json}.
Run \texttt{python3 anc/grid.py} with Node.js installed to check both.

The file \path{anc/chronology.json} contains the earlier text
and the GitHub record of the push of 17~December 2026
(commit \texttt{d52438cd94}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the strict and equality examples in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par